\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}

\hypersetup{pdftitle={The complexity exponent of the Kolakoski sequence exists},
 pdfauthor={Johnny Paglino},pdfsubject={Factor complexity of the Kolakoski sequence}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\A}{\{1,2\}}
\newcommand{\eps}{\varepsilon}
\newcommand{\R}{\mathcal R}
\newcommand{\Rp}{\mathcal R^+}
\newcommand{\W}{\mathcal W}
\newcommand{\D}{\mathcal D}
\newcommand{\F}{\mathcal F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\DeclareMathOperator{\BD}{BD}

\title[The complexity exponent of the Kolakoski sequence]{The complexity exponent of the\\ Kolakoski sequence exists}
\author{Johnny Paglino}
\thanks{Independent. ORCID \href{https://orcid.org/0009-0004-6768-9612}{0009-0004-6768-9612}.}
\date{December 2026}

\begin{document}
\begin{abstract}
Let $p_K(n)$ count the distinct blocks of length $n$ in the Kolakoski
sequence $K=1221121221\ldots$. We prove that $\log p_K(n)/\log n$ converges.
Write its limit as $1+d_K$. The same limit holds if we count only blocks
whose starting sites have positive upper Banach density. There are at least
$c n^{1+d_K}/\log(2n)$ such blocks for every $n\ge1$, with $c>0$.
We characterize $d_K$ as the unique nonnegative zero of a pressure function
formed from iterated run expansions that occur in $K$.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{The result}
The Kolakoski sequence $K=K_1K_2\cdots=1221121221\ldots$ begins with $1$
and equals its sequence of run lengths. A run is a maximal constant block.
Thus run $i$ consists of $K_i$ copies of $1$ for odd $i$ and of $2$ for even $i$.
A \emph{factor} is a finite block of consecutive letters. Write $L(K)$ for the
set of factors and $p_K(n)$ for the number of its words of length $n$.

For a word $w$ let $\nu_w(L)$ be the largest number of starts of $w$ in
$L$ consecutive sites of $K$. An occurrence may extend past the window.
The upper Banach density of the set of starts is
\[
  \BD(w)=\lim_{L\to\infty}\frac{\nu_w(L)}{L}
        =\inf_{L\ge1}\frac{\nu_w(L)}{L}.
\]
Indeed $\nu_w$ is subadditive by splitting windows. For $L=qm+r$,
$0\le r<m$, we have $\nu_w(L)\le q\nu_w(m)+r$, which gives the formula.
Write $L_+(K)=\{w:\BD(w)>0\}$ and let $p_+(n)$ count its words of length $n$.

\begin{theorem}\label{main}
There is a real number $d_K\ge0$ such that
\[
 \lim_{n\to\infty}\frac{\log p_K(n)}{\log n}
 =\lim_{n\to\infty}\frac{\log p_+(n)}{\log n}=1+d_K.
\]
More precisely, there is a constant $c>0$ and for every $\epsilon>0$
a constant $C_\epsilon>0$ such that for all $n\ge1$,
\begin{equation}\label{bounds}
 c\,\frac{n^{1+d_K}}{\log(2n)}
 \le p_+(n)\le p_K(n)\le C_\epsilon n^{1+d_K+\epsilon}.
\end{equation}
The number $d_K$ is the unique nonnegative zero of the function
$f$ in \eqref{pressure}. It satisfies $d_K\le d$, where $1+d$ is the
growth exponent of the language of all smooth words over $\A$.
\end{theorem}

In particular the same limit holds for the number of factors that occur
infinitely often. Their language lies between $L_+(K)$ and $L(K)$.
The proof of Theorem~\ref{main} uses no computation.

\subsection{Earlier work}
The \emph{derivative} of a finite word with runs of length at most two is
the list of run lengths with a $1$ deleted at each end where it occurs.
A single letter gives the empty word $\eps$, and a double letter gives $2$.
A word is \emph{smooth} if this operation can be repeated over $\A$ down to
$\eps$. Each nonempty factor of $K$ has a shorter factor as derivative, since
the retained runs are complete. Thus every factor of $K$ is smooth. Let $p(n)$ count all smooth
words of length $n$.

Dekking~\cite[p.~31-04]{Dek} bounded $p(n)$ by a power of $n$. For the
sequence itself he conjectured an asymptotic equivalent $c n^\rho$, where
$\rho=\log 3/\log(3/2)$. His sequence starts with $22$, as does the sequence
$\kappa$ of Cassaigne and Henry~\cite{CH}. We have $K=1\kappa$, so the
two counts differ by at most one at each length.

For the full smooth language see Weakley~\cite{Weakley}, Sing~\cite[\S7]{Sing}
and Cassaigne and Henry~\cite[\S3]{CH}. Cassaigne and Henry show that
$p(n)\ge c n^\rho$ and, with a computer-assisted estimate,
$p(n)=O(n^{\rho+0.00023})$ \cite[Corollary~1.38]{CH}.
Correia reports a smaller upper exponent in the abstract of~\cite{Cor}.
The existence of the exponent $1+d$ for this full count is proved
in~\cite[Theorem~2]{OA}. We recall the argument for $\A$ in
Section~\ref{comparison}.

Cassaigne and Henry~\cite[Theorem~1.40]{CH} obtain these same two powers
for the factor count of $\kappa$ if every smooth word occurs in it. If some smooth word is
absent and $\kappa$ is uniformly recurrent, they prove linear complexity.
Uniform recurrence means that each factor occurs with bounded gaps.
Theorem~\ref{main} needs neither a hypothesis on which words occur nor
one on how often they occur.

\subsection{What remains open}
We do not determine $d_K$, or even exclude $d_K=0$. The limit does not
give an asymptotic equivalent for $p_K(n)$. Whether every smooth word
occurs in $K$ remains open, as does the question of the frequency of $2$.

\subsection{Idea of the proof}
Track a gap between consecutive letters through repeated run expansions.
At each step keep one extra letter on each side. The resulting words
are indexed by strings of binary choices, called records. A factor of length $n$ with two right extensions can be described by
$n$, a record whose image has length less than $n$, and one of four
terminal words. This gives the upper bound.

For the lower bound we stop each record when its word first reaches
length $n$. The crucial comparison is made inside a long word. Mark
every sixth gap, then expand the word several more times. At each fixed
mark the expanded block remembers all the new choices. The blocks are
disjoint, and in a sufficiently long occurrence at least half the marks give
blocks of positive upper Banach density at any fixed expansion depth. This gives
one growth rate for the weighted counts in both languages. Finally each
stopped word supplies $n$ possible positions inside a longer factor.
At one fixed depth that factor can be counted at most six times.

\section{Records and occurrences}\label{records}

\subsection{Padded words}
For $e\in\A$ and a word $w=w_1\cdots w_l$ write $J_e(w)$ for the
word whose run lengths are
\[
                    1,w_1,\ldots,w_l,1
\]
and whose last letter is $e$. We call the first and last letters the pads.
For instance $J_1(\eps)=21$ and $J_2(21)=12212$.
This is the pair of primitives used in~\cite[\S3]{CH}, indexed here
by the last letter.

A \emph{record} $v$ is a word over $\A$. Its depth is $|v|$. Define
\[
 M(\eps)=\eps,\qquad M(ev)=J_e(M(v)),\qquad Y(v)=|M(v)|+4.
\]
The children of $v$ are $1v$ and $2v$, so its ancestors are its suffixes,
including $v$ itself. The map $M$ is injective. From a nonempty image
we read the last letter $e$, remove both pads and take the run lengths
of the interior to recover the parent image. The procedure ends at $\eps$.

Let $\W$ be the set of all records and put
\[
 \R=\{v:M(v)\in L(K)\},\qquad
 \Rp=\{v:M(v)\in L_+(K)\}.
\]
A subscript $k$ on any of these sets restricts the depth to $k$.

\begin{lemma}\label{size}
For every record $v$ and every $e\in\A$,
\begin{equation}\label{growth}
          \tfrac43 Y(v)\le Y(ev)\le\tfrac53 Y(v).
\end{equation}
\end{lemma}
\begin{proof}
If $M(v)$ has length $l$ and contains $t$ twos, then $Y(ev)=l+t+6$.
There are no three equal consecutive letters. In each of $\floor{l/3}$
disjoint triples both letters occur. Thus $l-2\le3t\le2l+2$, which gives
\eqref{growth}.
\end{proof}

\subsection{Lifting a block}
Use $(a,b]$ for the letters at sites $a+1,\ldots,b$. A gap is an empty
block $(a,a]$. In a word $w$ set $F(a)=1+\sum_{i=1}^a w_i$,
$0\le a\le |w|$. In $J_c(w)$ lift $(a,b]$ to
\begin{equation}\label{lift}
                    (F(a)-1,F(b)+1].
\end{equation}

\begin{lemma}\label{marks}
If the old block reads $M(v)$, its lift reads $M(ev)$, where $e$ is
the letter at $F(b)+1$. For fixed $w,b$ the map $c\mapsto e$ is bijective.
If $w$ has no three equal consecutive letters, two blocks with at least
six letters between them still have at least six letters between their lifts.
\end{lemma}
\begin{proof}
The runs of lengths $w_{a+1},\ldots,w_b$ fill $(F(a),F(b)]$.
The two neighbours differ from the adjacent runs, even at the ends of $w$,
where the pads supply them. For $a=b$ we get two different consecutive
letters. Changing $c$ complements the whole word without moving a boundary.
Finally, if the second block begins after cut $a'\ge b+6$, the number
of letters between the lifts is
\[
              F(a')-F(b)-2=\sum_{i=b+1}^{a'}w_i-2\ge6,
\]
since six consecutive letters include at least two twos.
\end{proof}

\subsection{Lifting in the sequence}
Let $P(a)=\sum_{i=1}^a K_i$ with $P(0)=0$. For $a\ge1$ set
$\lambda(a)=P(a)-1$ and $r(a)=P(a)+1$. Starting at the gap after site $g\ge1$,
write
\[
               I_j(g)=(\lambda^j(g),r^j(g)]
\]
when $\lambda^i(g)\ge1$ for $0\le i<j$. Powers denote iteration.

\begin{lemma}\label{gaps}
Each defined $I_j(g)$ reads $M(v)$ for a record of depth $j$.
For $g\ge2$ it is defined at every depth. Conversely every occurrence
of $M(v)$, $|v|=j\ge1$, is $I_j(g)$ for a unique $g$.
For $g'\ge g+6$ and both blocks defined,
\begin{equation}\label{apart}
                 \lambda^j(g')\ge r^j(g)+6.
\end{equation}
\end{lemma}
\begin{proof}
Run $a$ ends at $P(a)$. Thus the lift of $(a,b]$, $a\ge1$, is
$(P(a)-1,P(b)+1]$, by the argument of Lemma~\ref{marks}. Start with
$(g,g]$. Since $P(2)=3$ and $P(a)-a$ is nondecreasing, $\lambda(a)\ge a$
for $a\ge2$.

At depth one an occurrence of $12$ or $21$ straddles a unique run
boundary. At greater depth write $v=eu$. The pads of $J_e(M(u))$
ensure that all its interior runs are complete runs of $K$, say
$a+1,\ldots,b$. The left pad belongs to run $a$, so $a\ge1$.
The occurrence is $(P(a)-1,P(b)+1]$, and $(a,b]$ reads $M(u)$.
Iterating proves existence. Strict increase of $\lambda$ gives uniqueness.
Finally \eqref{apart} holds at depth zero and persists by the six-letter
estimate in Lemma~\ref{marks}, now with $P$ in place of $F$.
\end{proof}

\begin{lemma}\label{dict}
Both $\R$ and $\Rp$ contain all ancestors of each of their records,
and both contain a record at every depth.
\end{lemma}
\begin{proof}
The empty word starts at every site. For $v=eu$ with $u\ne\eps$,
the preceding proof takes each start $\lambda(a)+1$ of $M(v)$ to a
start $a+1$ of $M(u)$. This map is injective and cannot increase
distances. Thus $\nu_{M(v)}(L)\le\nu_{M(u)}(L)$.

Fix $k\ge1$. The $G-1$ gaps $2\le g\le G$ give distinct starts
$\lambda^k(g)+1\le 2^kG$, since $\lambda(a)\le2a-1$.
For arbitrarily large $G$ one fixed record of depth $k$ accounts
for at least $(G-1)/2^k$ of them, by finiteness. Dividing by $2^kG$
and using the existence of the density limit gives $\BD(M(v))\ge4^{-k}$
for that record $v$.
\end{proof}

We will also use the fact that a factor of a word in $L_+(K)$ belongs
to $L_+(K)$. Its starts include a fixed translate of all starts of the word.

\section{Weighted counts}\label{weighted}

For $\D=\W,\R$ or $\Rp$ and $s\ge0$ put
\[
           W_k(s)=\sum_{v\in\D_k}Y(v)^{-s}.
\]
Call these three sums $S_k,Z_k,Z_k^+$, respectively. All are positive
by Lemma~\ref{dict}. We first bound the sum over descendants of a
\emph{single} record. We will need this local bound again when we stop
at a prescribed length.

\begin{proposition}\label{block}
For $v\in\D$, $h\ge0$ and $s\ge0$,
\begin{equation}\label{local}
  \sum_{\substack{|b|=h\\bv\in\D}}Y(bv)^{-s}
        \le 72^s Y(v)^{-s} W_h(s).
\end{equation}
In particular, for all $j,h\ge0$,
\begin{equation}\label{sub}
          W_{j+h}(s)\le72^s W_j(s) W_h(s).
\end{equation}
For each $h$ there is a $j_0(h)$ such that for all $j\ge j_0(h)$
and $s\ge0$,
\begin{equation}\label{rare}
          Z_{j+h}(s)\le 2\cdot144^s Z_j(s) Z_h^+(s).
\end{equation}
\end{proposition}

\begin{proof}
For $h=0$ the assertions follow from $W_0(s)=4^{-s}$. Let $h\ge1$.

\emph{Marking gaps.}
In $M(v)$ of length $l$ mark the gaps after $6i$ letters for $0\le6i\le l$. Their number satisfies
\[
             m=\floor{l/6}+1\ge(l+1)/6\ge Y(v)/24.
\]
Write $b=c_h\cdots c_1$. Lift each marked gap successively in the
expansions with right pads $c_1,\ldots,c_h$. By Lemma~\ref{marks}
we get disjoint blocks in $M(bv)$ reading $M(p_i(b))$, one for each
mark $i$, where $|p_i(b)|=h$.

For each fixed $i$ the map $b\mapsto p_i(b)$ permutes the $2^h$ records
of depth $h$. Indeed write $p_i(b)=e_h\cdots e_1$. Once $c_1,\ldots,c_{t-1}$
are known, the current word and the location of the lifted mark are known.
By Lemma~\ref{marks} the letter $e_t$ then determines $c_t$.
Moreover, if $bv\in\D$ then $p_i(b)\in\D$, by the factor property.
We use only injectivity on this restricted set.

\emph{Summing over choices.}
Take any nonempty set $I$ of $r$ marks. Since each lifted block has
length at least two, its size $Y$ is at most three times its length.
Disjointness gives
\[
              Y(bv)\ge \tfrac13\sum_{i\in I}Y(p_i(b)).
\]
The function $x\mapsto x^{-s}$ is nonincreasing and convex on $(0,\infty)$.
Applying it to this inequality and then to the average gives
\begin{equation}\label{convex}
  Y(bv)^{-s}\le
    3^s r^{-s}\left(\frac1r\sum_{i\in I}Y(p_i(b))\right)^{-s}
    \le 3^s r^{-s-1}\sum_{i\in I}Y(p_i(b))^{-s}.
\end{equation}
Use all $m$ marks and sum over the allowed $b$. At each mark the sum
is at most $W_h(s)$ by injectivity. This proves \eqref{local}, since
$(3/m)^s\le72^s Y(v)^{-s}$. Summing over $v\in\D_j$ gives \eqref{sub}
by closure under ancestors.

\emph{Discarding rare words.}
Fix $h$ and let $Q=\R_h\setminus\Rp_h$. Since $Q$ is finite and each
of its images has upper Banach density zero, there is an $L_0$ such that
\[
          \sum_{p\in Q}\nu_{M(p)}(L)
           \le \frac{(3/5)^h}{48}\,L\qquad(L\ge L_0).
\]
Choose $j_0$ with $4(4/3)^{j_0}-4\ge L_0$. If $j=|v|\ge j_0$ and
$bv\in\R$, take any occurrence of $M(bv)$ in $K$. Its length $L$ satisfies
\[
           L_0\le Y(v)-4\le L\le (5/3)^h Y(v)
\]
by \eqref{growth}. At most $Y(v)/48\le m/2$ marks have $p_i(b)\in Q$,
since their blocks have distinct starts in this very window.
This is where control over \emph{every} long window is used.

Take for $I$ in \eqref{convex} the remaining marks $I_b$, which may
depend on $b$. Replace $r^{-s-1}$ by $(m/2)^{-s-1}$ before summing.
For fixed $i$ the map on those $b$ for which $i\in I_b$ is still injective,
now into $\Rp_h$. Hence
\[
 \sum_{\substack{|b|=h\\bv\in\R}}Y(bv)^{-s}
    \le 3^s(m/2)^{-s-1}m Z_h^+(s)
    \le 2\cdot144^s Y(v)^{-s}Z_h^+(s).
\]
Summing over $v\in\R_j$ proves \eqref{rare}.
\end{proof}

\subsection{The pressure and its zero}
By \eqref{sub}, $\log(72^s W_k(s))$ is subadditive in $k$. The same
division into blocks as for $\nu_w$ gives
\begin{equation}\label{fekete}
 f_W(s):=\lim_{k\to\infty}\frac{\log W_k(s)}k
  =\inf_{k\ge1}\frac{\log(72^s W_k(s))}k,\qquad
 W_k(s)\ge72^{-s}\exp(k f_W(s)).
\end{equation}
The last inequality holds also for $k=0$. The limit is finite since
$(4(5/3)^k)^{-s}\le W_k(s)\le2^k$. Comparing the summands at $0\le s<t$
by \eqref{growth} gives
\[
 (t-s)\log(4/3)\le f_W(s)-f_W(t)\le(t-s)\log(5/3).
\]
Thus $f_W$ is continuous and strictly decreasing from a nonnegative
value to $-\infty$. It has a unique zero on $[0,\infty)$.

Inclusion gives $f_{Z^+}\le f_Z$. To reverse this, fix $h\ge1$.
Iterating \eqref{rare} from $j_0=j_0(h)$ gives
\[
 Z_{j_0+rh}(s)\le Z_{j_0}(s)\big(2\cdot144^s Z_h^+(s)\big)^r.
\]
Take logarithms, divide by $j_0+rh$ and let $r\to\infty$. We get
$f_Z(s)\le h^{-1}\log(2\cdot144^s Z_h^+(s))$. Now let $h\to\infty$.
We have proved
\begin{equation}\label{pressure}
 f(s):=\lim_{k\to\infty}\frac1k
        \log\sum_{v\in\R_k}Y(v)^{-s}
      = f_Z(s)=f_{Z^+}(s),\qquad s\ge0.
\end{equation}
Let $d_K$ be the zero of $f$ and let $d$ be the zero of $f_S$. Since $Z_k\le S_k$,
we have $0\le d_K\le d$.

\section{The upper bound}\label{upper}

A word $w$ is \emph{right special} in $K$ if both $w1$ and $w2$ occur.
As every factor extends to the right, $p_K(n+1)-p_K(n)$ counts these
words of length $n$. The following estimate is from~\cite[Lemma~7.4]{OM}.
We give the proof since it explains the use of the right pad to index records.

\begin{lemma}\label{special}
For every $n\ge1$,
\[
 p_K(n+1)-p_K(n)\le4\,\#\{v\in\R:|M(v)|<n\}.
\]
\end{lemma}
\begin{proof}
Take a nonconstant right-special word $w$ with last letter $e$.
Its final visible run is a singleton since $we$ occurs. Form $u$ by listing
the visible run lengths except the last, omitting also the first if it
is one. Interior runs are complete, and an initial visible pair is complete
because no run in $K$ has length three. In $w(3-e)$ the last run of $w$ is complete
of length one. In $we$ it has grown to length two. As $K$ is its own
run-length sequence, $u1$ and $u2$ both occur. Moreover,
\begin{equation}\label{trim}
       w=J_e(u)\quad\text{or}\quad
       w\text{ is }J_e(u)\text{ with its first letter deleted}.
\end{equation}
The second case occurs when the first visible run was retained, so $u$
then starts with $2$.

If $u$ is nonempty, record $e$ and continue with $u$, which is shorter.
Stop at a constant word or when $u$ would be empty, without recording
another letter. The terminal word $t$ belongs to $\{1,2,12,21\}$.
Indeed a constant right-special word has length one, and an empty list
from a nonconstant word means that it has just two singleton runs.

Let $v=e_1\cdots e_k$ be the letters recorded in order. For fixed $e$,
$J_e$ preserves suffixes, since its run colours are determined from the
right and the preceding run supplies the left pad. This holds also for
the empty suffix. By \eqref{trim} the original word is the length-$n$
suffix of $J_{e_1}\cdots J_{e_k}(t)$, with $J_{e_1}$ outermost.

We claim that $M(v)$ is a \emph{proper} suffix of the original word.
At the terminal step $\eps$ is a proper suffix of $t$. To go back
one step, suppose $u=zx$ with $z\ne\eps$. The lengths of $J_e(u)$ and
its suffix $J_e(x)$ differ by the sum of the letters of $z$.
This is at least one, and at least two in the deletion case of
\eqref{trim} because $u$ begins with $2$. Thus $J_e(x)$ is still a
proper suffix of $w$. Induction proves the claim.

Consequently $v\in\R$ and $|M(v)|<n$. Given $n$, the pair $(v,t)$
determines the word, and there are at most four choices for $t$.
\end{proof}

For $s>d_K$ the pressure is negative, so $Z_k(s)$ decays at least
geometrically for large $k$. Every record counted in Lemma~\ref{special}
contributes at least $(n+4)^{-s}$ to the convergent series $\sum_k Z_k(s)$.
Thus
\[
       p_K(n+1)-p_K(n)\le 4(n+4)^s\sum_{k\ge0} Z_k(s).
\]
Summation with $s=d_K+\epsilon$ gives the upper bound in \eqref{bounds}.

\section{The lower bound}\label{lower}

\subsection{Stopping at a length}
For $n\ge1$ let $\F(n)$ consist of the records $v$ with $|M(v)|\ge n$
such that $|M(u)|<n$ for each proper ancestor $u$. Every sufficiently
deep record has a unique ancestor in $\F(n)$ by \eqref{growth}. Applying
the upper estimate there to the last step gives
\begin{equation}\label{overshoot}
             n\le |M(v)|<\tfrac53(n+4)-4=(5n+8)/3
                 \qquad(v\in\F(n)).
\end{equation}

\begin{lemma}\label{stops}
There is a $c>0$ such that for every $n\ge1$,
\[
     \#(\F(n)\cap\Rp)\ge c n^{d_K},
          \qquad \#\F(n)\ge c n^d.
\]
\end{lemma}
\begin{proof}
Take $(\D,W,a)=(\Rp,Z^+,d_K)$ or $(\W,S,d)$. Put $U_k=W_k(a)$.
Since $f_W(a)=0$, \eqref{fekete} gives $U_k\ge72^{-a}$.
There exists a constant $C$ such that for arbitrarily large $k$,
\begin{equation}\label{good}
                     \max_{0\le i\le k} U_i\le C U_k.
\end{equation}
Indeed if $U_k\le B$ always, take $C=72^a B$. Otherwise take $C=1$
at each depth where $U_k$ exceeds all earlier values.

Fix $n$ and choose such a $k$ with $4(4/3)^k\ge n+4$. Give each
$u\in\D_k$ weight $Y(u)^{-a}/U_k$. These weights sum to one.
For $v\in\D_j$, $j\le k$, the total weight of records with suffix $v$
is at most
\begin{equation}\label{mass}
         72^a Y(v)^{-a} U_{k-j}/U_k\le 72^a C Y(v)^{-a}
\end{equation}
by \eqref{local} and \eqref{good}. Group the records by their unique
ancestor in $\F(n)$. Each such ancestor belongs to $\D$ and has size
at least $n+4$. By \eqref{mass} each group carries at most $72^a C n^{-a}$.
There must therefore be at least $n^a/(72^a C)$ groups.
\end{proof}

\subsection{Counting positions}
If $\BD(w)>0$, $l\ge0$ and $l+|w|\le N$, some word $x\in L_+(K)$
of length $N$ contains $w$ after exactly $l$ letters.
Indeed, for the finite set $T$ of all such length-$N$ contexts in $K$,
\[
                      \nu_w(L)\le l+\sum_{x\in T}\nu_x(L).
\]
Discard starts at sites at most $l$ and shift the remaining starts left
by $l$. They still fit in a window of $L$ sites and each gives a context
in $T$. Divide by $L$ and take the limit. In particular, taking $l=0$
and $N=|w|+1$ shows that $p_+$ is nondecreasing, with $p_+(0)=1$.

\begin{lemma}\label{positions}
Fix $n,j\ge1$ and put $V=\F(n)\cap\Rp_j$. Then
\[
                           p_+(4n)\ge n\,\#V/6.
\]
\end{lemma}
\begin{proof}
For each $v\in V$ and $0\le l<n$ choose a word $x(v,l)\in L_+(K)$
of length $4n$ with $M(v)$ at offset $l$. This is possible since
\eqref{overshoot} gives $3(l+|M(v)|)<8n+5\le12n+1$ and lengths are integers.

Fix one resulting word $x$ and a single occurrence $(y,y+4n]$ of $x$ in
$K$. For every pair giving $x$, the block
\[
                     (y+l,y+l+|M(v)|]
\]
is $I_j(g)$ for a gap $g$ by Lemma~\ref{gaps}. Distinct pairs give
distinct gaps. Indeed at a fixed depth the gap determines the block,
hence $l$ by its position and $v$ by injectivity of $M$.

Two different gaps in the same residue class modulo six would give
disjoint blocks by \eqref{apart}. Since both lengths are at least $n$,
their starts would be at least $n$ apart, yet all starts are among
$y+1,\ldots,y+n$. Thus at most six pairs give $x$.
\end{proof}

\subsection{Conclusion for \texorpdfstring{$K$}{K}}
The parent of a stopped record of depth $j$ has size at least
$4(4/3)^{j-1}$ and less than $n+4$. Thus the number of possible depths
is at most
\[
             1+\frac{\log((n+4)/4)}{\log(4/3)}\le C\log(2n).
\]
By Lemma~\ref{stops} one depth contains at least $c' n^{d_K}/\log(2n)$
stopped records from $\Rp$. Applying Lemma~\ref{positions} gives
\[
                 p_+(4n)\ge c'' n^{1+d_K}/\log(2n).
\]
The choice of a single depth is the only loss of a logarithm in the proof.

For $N\ge4$ take $n=\floor{N/4}$. Then $4n\le N\le7n$.
Use monotonicity of $p_+$ and $\log(2n)\le\log(2N)$, reducing the
constant for $N<4$. This proves \eqref{bounds}. Taking logarithms
and dividing by $\log N$ gives a lower limit at least $1+d_K$ since
$\log\log(2N)/\log N\to0$. The upper limit is at most $1+d_K+\epsilon$
for every $\epsilon>0$. This proves both limits. It remains to identify
the comparison exponent $1+d$.

\section{The full language and the measure centre}\label{comparison}

\subsection{All smooth words}
For completeness we give the binary case of the counting argument
in~\cite[\S3]{CH}, following Weakley~\cite{Weakley}. It yields
\begin{equation}\label{full}
             p(n+1)-p(n)=1+\#\{v\in\W:|M(v)|<n\}.
\end{equation}

First, factors of smooth words are smooth. Deleting a letter from
either end leaves a derivative that is a factor of the previous derivative,
so induction on length suffices. Every smooth word extends to the right
in the smooth language. This is immediate for the empty word and single
letters. After a final double run, append the opposite letter, leaving
the derivative unchanged. After a final singleton of a nonconstant word,
extend its shorter derivative by induction. To append $1$ to the derivative,
append the opposite letter to the word, and to append $2$, repeat its
last letter. Reversal gives left extensions as well.

For a smooth word $w$ write $l(w),r(w)$ for the numbers of possible
left and right letters, and $b(w)$ for the number of possible pairs of
neighbours, in the smooth language. Summing
\[
                 b(w)-l(w)-r(w)+1
\]
over length $n$ gives $p(n+2)-2p(n+1)+p(n)$. The contribution vanishes
if either side has only one choice, by extendability. The empty word
contributes one. A single letter has three pairs and contributes zero.

A longer word with two choices on both sides has singleton end runs
and so equals $J_e(u)$ for its derivative $u$. Conversely, for any
smooth $u$ the word $J_e(u)$ is smooth. The pairs around $J_e(u)$
correspond bijectively to those around $u$. On each side an added
letter different from the pad gives a $1$ in the derivative, and one
equal to the pad gives a $2$. The two pads belong to different runs even for $u=\eps$, so each
choice encodes its own end. The projections of
the legal pairs give all one-sided extensions. Thus $J_e(u)$ and $u$
have the same contribution. By induction precisely the words $M(v)$
contribute one, all others zero. Summing from $p(1)-p(0)=1$ gives
\eqref{full}.

The finite binary tree stopped at $\F(n)$ has two children at each
internal vertex. It has one more leaf than internal vertices, so the
right side of \eqref{full} equals $\#\F(n)$ for $n\ge1$. Lemma~\ref{stops}
bounds this below by $c n^d$. For every $s>d$ the series $\sum_k S_k(s)$
converges, giving the upper bound $O(n^s)$ in \eqref{full} as in
Section~\ref{upper}. Summation gives $\lim_{n\to\infty}\log p(n)/\log n=1+d$,
completing the proof of Theorem~\ref{main}.

\subsection{An interpretation of the lower count}
Let $X_K$ be the set of two-sided sequences over $\A$ whose factors
all occur in $K$. Its \emph{measure centre} is the closure of the union
of the supports of the shift-invariant probabilities on $X_K$.

\begin{corollary}\label{centre}
The measure centre of $X_K$ has exactly $p_+(n)$ factors of length $n$.
In particular its complexity exponent is $1+d_K$.
\end{corollary}
\begin{proof}
Let $[w]$ be the cylinder specifying $w$ starting at coordinate zero,
and $T$ the left shift. We show that $\BD(w)$ is the maximum of
$\mu[w]$ over the invariant probabilities on $X_K$. For any such
probability the expected number of starts in $L$ sites is $L\mu[w]$.
It is at most $\nu_w(L)$ since the whole block needed to test these
starts occurs in $K$.

Conversely extend $K$ arbitrarily to the left to obtain a two-sided
point $y$ with $y_i=K_i$ for $i\ge1$. For each $L$ take a window
$(a_L,a_L+L]$ realizing $\nu_w(L)$ and form
\[
               \mu_L=\frac1L\sum_{i=a_L+1}^{a_L+L}\delta_{T^i y}.
\]
Take a weakly convergent subsequence on the compact full shift. The limit
is invariant, since for every continuous $g$ the difference of the
integrals of $g$ and $g\circ T$ is at most $2\|g\|_\infty/L$ in absolute
value by cancellation. Cylinders are open and closed, so the limit
assigns $[w]$ mass $\BD(w)$. A word absent from $K$ can occur at a
fixed coordinate $t\in\Z$ in at most $|t|$ of these translates, since
$i+t\le0$ is necessary. There are only countably many words and coordinates.
Hence the limit gives full mass to $X_K$.

An open cylinder meets the measure centre exactly when it meets some
support, or equivalently has positive mass for some such probability.
By invariance the coordinate is immaterial. Theorem~\ref{main} now applies.
\end{proof}

\section{Availability and use of AI}\label{availability}

\emph{Availability.} Theorem~\ref{main} first appeared on
22 December 2026, as a research note in the author's own public repository
\href{https://github.com/paglijoh-code/kolakoski-results/tree/96ba0a19ea91f2936ece4ef71a111f88164dfd99/results/structure/complexity-exponent}{\texttt{paglijoh-code/kolakoski-results}}.
This paper is the full account of that result.

\emph{Use of AI.} The result was discovered with AI research tools directed
by the author. The text of this paper was written mainly by AI tools.
Several AI referees checked the proof line by line, some of them without
seeing earlier reports. The changes they asked for were made.

\emph{Reading.} The author has read the abstract and the introduction,
and relies on the Lean proof described below and on checks by AI referees
for the rest.

No person has checked the proof line by line. There has been no peer
review by a journal.

\emph{Formal proof.} Theorem~\ref{main} has a complete proof in Lean~4,
also written with AI tools. The package
\href{https://github.com/paglijoh-code/complexity-exponent-palomar}{\texttt{complexity-exponent-palomar}}
states the theorem from elementary definitions and proves it. It has been
built in full on a clean machine. The proof is checked by Lean's kernel and
uses only Lean's three standard axioms (\texttt{propext},
\texttt{Classical.choice}, \texttt{Quot.sound}). Corollary~\ref{centre} is
proved separately, in the file \texttt{CxCentre.lean} in the folder
\texttt{lean} of the repository named above.

\end{document}